\documentclass[11pt,letterpaper,oneside]{article}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,mathtools,mathrsfs}
\usepackage{newtxtext,newtxmath}
\usepackage{booktabs,adjustbox,graphicx,xurl}
\usepackage[dvipsnames]{xcolor}
\usepackage[unicode,colorlinks=true,linkcolor=MidnightBlue,urlcolor=MidnightBlue,
  pdfauthor={Zibo Diao (Tsinghua University)},pdftitle={The Exact Detour Formula for Hidden Permutations with Two Controls}]{hyperref}
\usepackage{bookmark}
\usepackage{enumitem}
\setlist{itemsep=3pt,topsep=4pt}
\allowdisplaybreaks
\newsavebox{\formulabox}
\newcommand{\fitmath}[1]{%
  \sbox{\formulabox}{$\displaystyle #1$}%
  \ifdim\wd\formulabox>.885\linewidth
    \resizebox{.885\linewidth}{!}{\usebox{\formulabox}}%
  \else\usebox{\formulabox}\fi}
\newcommand{\maketitlepage}[2]{%
  \thispagestyle{empty}
  \pdfbookmark[1]{Title and abstract}{cover}
  \begin{center}
  \vspace*{0.36in}
  {\LARGE\bfseries #1\par}
  \vspace{1.1em}
  {\large Zibo Diao\\[4pt]{\normalsize Tsinghua University}\par}
  \vspace{1.25em}
  {\large\bfseries Abstract\par}
  \end{center}
  \noindent #2\par
  \clearpage}
\begin{document}
\pagenumbering{roman}
\maketitlepage{The Exact Detour Formula\\[3pt]for Hidden Permutations with Two Controls}{A hidden permutation tensor gives its control sites the name of a permutation and its data sites a word and its permuted copy. We determine its asymptotic logarithmic price over every field, for every ordinary normalized tensor spectral point and every fixed alphabet size \(D\ge 2\). With two controls at positive distance, subtracting the price of the permutation label and dividing by \(n\ln D\) gives a limit equal to the shortest length of a route between the data sites that visits the control segment. No common projection or flatness assumption is needed.

For arbitrary nonempty control sets, we identify the limit with a capacity over families of matrices of unrestricted rank. We show how one hidden permutation simulates these tests and how their joint price bound yields a spectral extension with one new site incident to both data lines. An exterior algebra identity then shows that the position of a point on a control segment determines all extended tensor prices. We also prove additivity for finitely many lines sharing a permutation and uniform convergence for two controls at fixed alphabet size.}
\clearpage
\pagenumbering{arabic}
\setlength{\emergencystretch}{6em}
\tolerance=1500

\section{Introduction}

Consider \(n\) parallel channels between two data sites \(K\) and \(V\). A permutation rearranges the channels, and a set \(S\) of control sites receives its name. If the receiving site knows the permutation, it can undo the rearrangement by a local change of coordinates. Without that information, its local operation must work for every permutation at once. How much does this distinction cost?

Tensor restriction provides a model in which to ask this question. A restriction applies one linear map at each site, without communication between sites. A tensor spectral point assigns a nonnegative value to each tensor, monotonically under restriction, multiplicatively under tensor products, and additively under full direct sums. Taking logarithms turns multiplication into addition. We call the resulting quantity the price.

For a finite set \(B\) of sites, a nonempty control set \(S\subseteq B\), and data sites \(K,V\in B\), the hidden permutation tensor is
\[\fitmath{T_n(D)=
\sum_{\pi\in\mathfrak S_n}\sum_{w\in[D]^n}
e_\pi^{\otimes S}\otimes e_w^{(K)}
\otimes e_{\pi w}^{(V)},}\]
where \((\pi w)_{\pi(j)}=w_j\). Each control receives the same label \(\pi\). The two data slots carry the input and output words. Sites may play more than one role.

Write \(J\) for the logarithmic price. A common \(q\)-valued label at a set \(A\) of sites has price \(W(A)\ln q\), for a number \(W(A)\) determined by the spectral point. A line carrying a common label between two sites defines their distance:
\[\fitmath{d(x,y)=W(\{x,y\}).}\]
These distances form a pseudometric. In particular, the control label in \(T_n(D)\) has price \(W(S)\ln(n!)\).

Our principal result determines the remaining price when \(S=\{a,b\}\) and \(d(a,b)>0\). In any compatible complete geodesic spectral realization, let \(I=[a,b]\) be the control segment. For every fixed integer \(D\ge 2\),
\[\fitmath{\begin{aligned}
J(T_n(D))
={}&d(a,b)\ln(n!)\\
&+n\ln D\min_{z\in I}
\bigl(d(K,z)+d(z,V)\bigr)+o(n).
\end{aligned}}\]
The minimum is the length of a shortest route from \(K\) to \(V\) that visits \(I\). The result holds over arbitrary fields, without restrictions on characteristic or cardinality.

\subsection{The obstacle: two endpoints must agree on one point}

Chessa introduced the hidden permutation tensor and formulated the detour conjecture in Definition 4 and Conjecture 21 of [1]. Lemma 3 and Theorem 1 of [2] establish limit existence and a controlled-vector characterization for coincident data endpoints. Theorem 2 of [2] proves the detour formula under a common-projection hypothesis and under a specified flat-trapezoid hypothesis.

The distinction between separate and joint optimization explains the difficulty outside these cases. Set
\[\fitmath{M_K=\min_{z\in I}d(K,z),
\qquad
M_V=\min_{z\in I}d(V,z).}\]
Separate endpoint tests give the quantity
\[\fitmath{M_K+M_V
=\min_{p,q\in I}\bigl(d(K,p)+d(q,V)\bigr).}\]
The desired quantity is instead
\[\fitmath{\delta_I(K,V)=
\min_{z\in I}\bigl(d(K,z)+d(z,V)\bigr).}\]
When the projections differ, the two optimizations need not agree. Even combining the separate endpoint bound with the direct distance and two additional midpoint bounds can leave a strict gap, as an example below demonstrates.

We address this obstacle by replacing controlled vectors with controlled matrices. The distinction is that a general matrix can test the two endpoints jointly. Restricting the matrices to rank one would discard precisely this possibility.

\subsection{Proof ideas}

The proof has three parts.

\textbf{Simulating controlled matrices.} For an arbitrary family of \(r\times r\) matrices \(A_0,\ldots,A_{m-1}\), consider the tensor
\[\fitmath{\mathsf X(\mathbf A)=
\sum_{i=0}^{m-1}e_i^{\otimes S}\otimes A_i^{(K,V)}.}\]
Its gain over the control price is \(J(\mathsf X(\mathbf A))-W(S)\ln m\). We prove that the supremum of this gain divided by \(\ln r\) is exactly the normalized asymptotic price of a hidden permutation.

The difficult direction is to recover an arbitrary matrix family from a hidden permutation. We introduce auxiliary labels \(\gamma\) and matrices \(B_\gamma\) satisfying
\[\fitmath{B_{\gamma+\epsilon_i}-B_\gamma=A_i.}\]
A line of dimension \(2r\) realizes this difference by local maps at its two ends. The endpoints, however, now have different auxiliary labels. Interpolation and an integer-weight degeneration turn these labels into matching labels while preserving the same permutation on the matrix data. A type decomposition recovers nearly all the price invested in the auxiliary labels. Tensor powers of the matrix test remove the remaining constant loss.

Relative-permutation decompositions and type decompositions also appear in Lemmas 9 and 10 of [2]. Here the crucial additional requirement is to recover the matrix data and the auxiliary labels under one and the same permutation.

\textbf{Extending a spectral point under a joint price bound.} We next show that the matrix capacity equals the minimum price of two lines incident to a single new site \(o\), over extensions that preserve all old prices and allow the control label to be copied to \(o\) for free.

The extension must simultaneously satisfy a bound on the enlarged control label and a bound on the product of the two lines. We prove a general extension criterion: prescribed bounds on finitely many tensors can be realized by one spectral point if and only if all mixed powers satisfy corresponding bounds after arbitrary contraction at the new site. The proof first constructs additive states satisfying the bounds, then obtains multiplicativity by compactness and successive approximate eigenstate constructions.

\textbf{Identifying the new site.} An extension obtained by this criterion does not initially belong to the prescribed geometric realization. For two controls, we prove directly from the spectral axioms that copying the control label to \(o\) is free exactly when
\[\fitmath{d(a,o)+d(o,b)=d(a,b).}\]
We then prove a stronger rigidity statement: if \(x,y\) both satisfy this distance equality, then
\[\fitmath{d(x,y)=|d(a,x)-d(a,y)|.}\]
The proof uses a telescoping identity on exterior powers. It expresses a large line between \(x\) and \(y\), together with an auxiliary line between \(a\) and \(b\), as a sum of only logarithmically many tensors with controlled prices.

Lemma 6 of [2] identifies the free set for two controls using spectral geometry, and Proposition 7 of [2] compares realizations by adjoining a grid. Our argument instead proves that a segment coordinate uniquely determines the entire extended spectral point. It requires neither an embedding of arbitrary extensions into a fixed realization nor a general curvature theorem.

\subsection{Further results and scope}

For every nonempty control set \(S\), we obtain the capacity and spectral-extension formula. For a fixed finite list of data lines sharing one permutation, the excess price per channel is the sum of their individual capacities weighted by their logarithmic alphabet sizes. Different lines may use different optimal contact points, although the two endpoints of each line must use the same contact point.

For two controls and each fixed \(D\ge 2\), convergence is uniform over all fields, finite site sets, ordinary normalized spectral points, and assignments of the control and data sites. The proof does not give an effective convergence rate. The fixed-alphabet condition matters: sufficiently fast alphabet growth can reduce the normalized excess price to the direct distance.

For general control sets of size at least three, the extension formula does not by itself identify the optimum with a free point of an arbitrary prescribed spectral realization. The two-control proof relies on the special one-dimensional description of free extensions.

\section{Tensor prices and the main results}

\subsection{Spectral points}

Let \(\mathbb k\) be an arbitrary field, and let \(B\) be a finite set with \(|B|\ge 2\). A \(B\)-tensor has one finite-dimensional vector space at each site. Multiple formal slots at the same site are combined by tensor product. Unused sites receive one-dimensional factors.

Write \(U\preceq T\) if a tensor product of local linear maps sends \(T\) to \(U\). Products of tensors are taken sitewise, and are denoted by \(TU\) or \(T\otimes U\). The full direct sum \(T\oplus_B U\) uses separate coordinate blocks at every site of \(B\).

An ordinary normalized spectral point is a function \(F\) from \(B\)-tensors over \(\mathbb k\) to \(\mathbb R_{\ge 0}\) satisfying
\[\fitmath{\begin{gathered}
F(0)=0,\qquad F(\mathbf 1)=1,\\
U\preceq T\ \Longrightarrow\ F(U)\le F(T),\\
F(TU)=F(T)F(U),\\
F(T\oplus_B U)=F(T)+F(U).
\end{gathered}}\]
Here \(\mathbf 1\) is the unit tensor. We use natural logarithms and write
\[\fitmath{J(T)=\ln F(T),\qquad J(0)=-\infty.}\]

For a nonempty \(A\subseteq B\), define
\[\fitmath{\Delta_A(q)=\sum_{i=0}^{q-1}e_i^{\otimes A}.}\]
Every nonzero tensor \(Y\) restricts to \(\mathbf 1\) by local linear functionals. Expanding it into simple tensors gives an integer \(b_Y\ge 1\) such that
\[\fitmath{\mathbf 1\preceq Y\preceq\Delta_B(b_Y).}\]
Consequently \(1\le F(Y)\le b_Y\).

The function \(q\mapsto F(\Delta_A(q))\) is nondecreasing and multiplicative. For \(q\ge 2\), compare \(q^k\) with the two adjacent powers of \(2\). Taking logarithms, dividing by \(k\), and letting \(k\) tend to infinity gives
\[\fitmath{J(\Delta_A(q))=W(A)\ln q,
\qquad
W(A)=\frac{J(\Delta_A(2))}{\ln 2}.}\]
Full direct-sum additivity gives \(W(B)=1\), while \(W(\{x\})=0\). Deleting copies of a common label is a restriction, so \(W\) is monotone under inclusion and \(0\le W(A)\le 1\).

Let \(E_{xy}(q)\) denote a \(q\)-dimensional line, with one formal slot at each of \(x,y\):
\[\fitmath{E_{xy}(q)=\sum_{i=0}^{q-1}e_i^{(x)}\otimes e_i^{(y)}.}\]
Its price is \(d(x,y)\ln q\), where
\[\fitmath{d(x,y)=W(\{x,y\}).}\]
When \(x=y\), we retain both formal slots, and the line is a nonzero local vector of price zero. Composing lines by contraction proves the triangle inequality.

\subsection{Hidden permutations and controlled matrices}

Fix a nonempty \(S\subseteq B\), put \(L=W(S)\), and fix \(K,V\in B\). For positive integers \(n,D\), let \(T_n(D)\) be the tensor in the introduction. We use \([D]\) for an alphabet of cardinality \(D\), with any fixed indexing of its basis.

Define the excess price
\[\fitmath{f_n(D)=J(T_n(D))-L\ln(n!).}\]

For integers \(m\ge 1\), \(r\ge 2\), and a family
\[\fitmath{\mathbf A=(A_0,\ldots,A_{m-1}),
\qquad A_i\in\mathbb k^{r\times r},}\]
write
\[\fitmath{A_i^{(K,V)}
=\sum_{x,y=1}^r(A_i)_{xy}e_x^{(K)}\otimes e_y^{(V)}}\]
and
\[\fitmath{\mathsf X(\mathbf A)=
\sum_{i=0}^{m-1}e_i^{\otimes S}\otimes A_i^{(K,V)}.}\]
The controlled-matrix capacity is
\[\fitmath{\mathcal C_F(S;K,V)=
\sup_{\substack{m\ge 1,\ r\ge 2,\ \mathbf A\\
\mathsf X(\mathbf A)\ne 0}}
\frac{J(\mathsf X(\mathbf A))-L\ln m}{\ln r}.}\tag{1}\]
We abbreviate it to \(\mathcal C\) when the underlying data are fixed.

\subsection{Spectral extensions}

Let \(o\notin B\) be a new formal site. For an old tensor \(Y\), let \(\overline Y\) denote the tensor obtained by adding a one-dimensional factor at \(o\).

A same-scale extension of \(F\) is an ordinary normalized spectral point \(\widehat F\) on \(B\cup\{o\}\) satisfying
\[\fitmath{\widehat F(\overline Y)=F(Y)}\]
for every old tensor \(Y\). Such an extension is free for \(S\) if
\[\fitmath{\widehat W(S\cup\{o\})=L.}\]
Let \(\mathcal E_F(S)\) denote the set of these free same-scale extensions.

\textbf{Theorem 1.} For every field, every ordinary normalized spectral point \(F\), every nonempty control set \(S\), every pair of data sites \(K,V\), and every fixed integer \(D\ge 2\),
\[\fitmath{\begin{aligned}
\lim_{n\to\infty}\frac{f_n(D)}{n\ln D}
&=\mathcal C_F(S;K,V)\\
&=\min_{\widehat F\in\mathcal E_F(S)}
\bigl(\widehat d(K,o)+\widehat d(o,V)\bigr).
\end{aligned}}\tag{2}\]
In particular, the limit exists, its value is independent of \(D\), and the minimum is attained.

\subsection{The two-control formula}

A compatible spectral realization \(X\) preserves the prices of old tensors. On every finite configuration of positive diameter, its prices are a positive multiple of the logarithm of an ordinary normalized spectral point. These prices agree on overlapping supports, and line prices give the distances of \(X\).

We consider a complete geodesic spectral realization, although the proof only needs the preceding properties and a geodesic between the two controls.

\textbf{Theorem 2.} Suppose \(S=\{a,b\}\) and \(L=d(a,b)>0\). In any compatible complete geodesic spectral realization \(X\), let \(I=[a,b]\). For every fixed integer \(D\ge 2\),
\[\fitmath{\lim_{n\to\infty}
\frac{J(T_n(D))-L\ln(n!)}{n\ln D}
=
\min_{z\in I}\bigl(d(K,z)+d(z,V)\bigr).}\tag{3}\]
There is no hypothesis on the projections of \(K,V\) or on the existence of a flat configuration containing them.

\section{Price inequalities and common labels}

\subsection{Moving slots and adding tensors}

Moving a slot of dimension \(r\) from \(x\) to \(y\) can be accomplished by supplying \(E_{xy}(r)\) and contracting at \(x\). Moving the slot in the opposite direction gives the reverse comparison. Thus, for nonzero tensors,
\[\fitmath{|J(T_{\mathrm{new}})-J(T_{\mathrm{old}})|
\le d(x,y)\ln r.}\tag{4}\]
In particular, slots may be moved between zero-distance sites without changing their prices.

At a site already holding a standard basis label, duplicating the label is free. The maps \(e_i\mapsto e_i\otimes e_i\) and \(e_i\mapsto 1\) implement copying and deletion, respectively.

For tensors of the same format, their ordinary sum is a restriction of their full direct sum. Hence
\[\fitmath{\begin{aligned}
F\left(\sum_{\nu=1}^hY_\nu\right)
&\le\sum_{\nu=1}^hF(Y_\nu),\\
J\left(\sum_{\nu=1}^hY_\nu\right)
&\le\max_\nu J(Y_\nu)+\ln h.
\end{aligned}}\tag{5}\]
The distinction between an ordinary sum and a full direct sum will be important throughout.

\subsection{Formal parameters over arbitrary fields}

Our constructions use interpolation over a rational function field and degenerations with integer weights. The following comparison allows both operations without assuming that the given spectral point extends to a larger field.

\textbf{Lemma 3.} Let \(U,Y\) be \(B\)-tensors over \(\mathbb k\). Suppose there are local matrices
\[\fitmath{M_x(t,\varepsilon)\in
\operatorname{Mat}\bigl(\mathbb k(t)[\varepsilon,\varepsilon^{-1}]\bigr)}\]
such that
\[\fitmath{Z(t,\varepsilon)=
\left(\bigotimes_{x\in B}M_x(t,\varepsilon)\right)U}\]
has all coordinates in \(\mathbb k(t)[\varepsilon]\) and satisfies \(Z(t,0)=Y\). Then \(F(Y)\le F(U)\).

\textbf{Proof.} Clear the denominators in \(t\) separately in each local matrix. Let \(p(t)\ne 0\) be the product of the clearing factors, so the resulting tensor is \(p(t)Z(t,\varepsilon)\).

Write \(ct^e\) for the lowest nonzero term of \(p(t)\), with \(c\in\mathbb k^\times\). For every positive integer \(k\),
\[\fitmath{[t^{ek}\varepsilon^0]
\bigl(p(t)Z(t,\varepsilon)\bigr)^{\otimes k}
=c^kY^{\otimes k}.}\]
At each site, expand the \(k\)-th tensor power of the cleared local matrix in powers of \(t\) and \(\varepsilon\). Each exponent ranges over \(O(k+1)\) integers, allowing negative local exponents of \(\varepsilon\).

The displayed coefficient is therefore a sum of at most \(O((k+1)^{2|B|})\) local restrictions of \(U^{\otimes k}\). All coefficient matrices are over the original field. The implicit constant depends only on the fixed local matrices and \(B\).

Nonzero scalar multiplication preserves spectral values. Applying (5) gives
\[\fitmath{F(Y)^k\le O((k+1)^{2|B|})F(U)^k.}\]
Taking \(k\)-th roots and sending \(k\) to infinity proves the claim. \(\square\)

\subsection{The cost of copying a common label}

The following inequality is the common-label copying proposition of [3]. We give a proof using Lemma 3 to make the field assumptions explicit.

\textbf{Lemma 4.} Suppose \(C\subseteq B\) is nonempty and \(Y\) has a common \(q\)-valued standard basis label at all sites in \(C\). Let \(Y'\) be obtained by adding a copy of that label at \(z\notin C\). Then
\[\fitmath{J(Y')\le J(Y)+
\bigl(W(C\cup\{z\})-W(C)\bigr)\ln q.}\tag{6}\]

\textbf{Proof.} The cases \(Y=0\) and \(q=1\) are immediate. If \(C\) consists of one site, supply a \(q\)-dimensional line from that site to \(z\).

Otherwise, write \(C=\{1,\ldots,p\}\), with \(p\ge 2\), and denote the common label by \(h\in\{0,\ldots,q-1\}\). Start with
\[\fitmath{Y\Delta_{C\cup\{z\}}(Q),
\qquad Q=2p(q-1)+1.}\]
Introduce new labels \(v_1,\ldots,v_p\) at the sites in \(C\) and a label \(g\) at \(z\), all in \(\{0,\ldots,q-1\}\).

We first enforce the integer equality
\[\fitmath{g=h+\sum_{j=2}^pv_j-(p-1)v_1.}\]
Use the respective local exponents
\[\fitmath{q-1-h+(p-1)v_1,\qquad
q-1-v_j\quad(2\le j\le p),\qquad g.}\]
Their sum lies between \(0\) and \(2p(q-1)\). It equals \(p(q-1)\) precisely under the desired equality.

Choose \(Q\) distinct interpolation nodes in \(\mathbb k(t)\). The supplied common label selects the same node at all sites. Each site uses the indicated power of that node, and site \(1\) also supplies the interpolation coefficient for extracting degree \(p(q-1)\). This constructs the required indicator. The output has coefficients over \(\mathbb k\), so Lemma 3 applies.

On the retained support,
\[\fitmath{(g-h)^2=
g^2-h^2-2h\sum_{j=2}^pv_j+2(p-1)hv_1.}\]
The right-hand side is a sum of local integer weights, since each site in \(C\) knows \(h\). Using these weights as powers of \(\varepsilon\) and taking the constant term retains exactly \(g=h\).

The remaining labels satisfy
\[\fitmath{\sum_{j=2}^pv_j=(p-1)v_1.}\]
On this support,
\[\fitmath{\sum_{j=2}^pv_j^2-(p-1)v_1^2
=\sum_{j=2}^p(v_j-v_1)^2.}\]
A second local-weight degeneration retains precisely the terms with all \(v_j\) equal.

Their common value is independent of \(h\), so the resulting tensor is \(Y'\Delta_C(q)\). Lemma 3 gives
\[\fitmath{J(Y')+W(C)\ln q
\le J(Y)+W(C\cup\{z\})\ln Q.}\]

Apply the construction to \(Y^{\otimes k}\), combining its labels into one \(q^k\)-valued label. Divide by \(k\) and use
\[\fitmath{\lim_{k\to\infty}
\frac{\ln(2p(q^k-1)+1)}{k}=\ln q.}\]
This proves (6). \(\square\)

The squares in this proof are squares of integers used as exponents. No positive-definiteness property of a quadratic form over \(\mathbb k\) is required.

\subsection{A block lower bound}

\textbf{Corollary 5.} Let
\[\fitmath{Y=\sum_{\eta=1}^h e_\eta^{\otimes C}\otimes Y_\eta,
\qquad \varnothing\ne C\subseteq B,}\]
where all \(Y_\eta\ne 0\). Then
\[\fitmath{J(Y)\ge W(C)\ln h+\min_\eta J(Y_\eta).}\tag{7}\]

\textbf{Proof.} Copy the label \(\eta\) successively to every site of \(B\). By Lemma 4, the total price increase is at most \((1-W(C))\ln h\).

The resulting tensor is the full direct sum of the \(Y_\eta\). Its price is
\[\fitmath{\ln\sum_{\eta=1}^h\exp J(Y_\eta)
\ge \ln h+\min_\eta J(Y_\eta).}\]
Subtracting the copying cost proves the bound. \(\square\)

After applying (7), we may estimate each fixed block using maps that depend on its fixed label. This does not grant the noncontrol sites access to the label in the original tensor.

\subsection{Comparing alphabets and lengths}

For positive integers \(q_1,q_2\),
\[\fitmath{\begin{aligned}
f_n(q_1q_2)&\le f_n(q_1)+f_n(q_2),\\
q_1\le q_2&\ \Longrightarrow\ f_n(q_1)\le f_n(q_2).
\end{aligned}}\tag{8}\]

For the first inequality, take the product of two independent hidden permutations. Relabel the control pair as
\[\fitmath{(\pi_1,\sigma),\qquad \sigma=\pi_2\pi_1^{-1}.}\]
In each fixed \(\sigma\)-block, applying \(\sigma^{-1}\) to the second word at \(V\) makes the two permutations identical. The block is then locally equivalent to \(T_n(q_1q_2)\). Corollary 5 gives
\[\fitmath{J(T_n(q_1))+J(T_n(q_2))
\ge L\ln(n!)+J(T_n(q_1q_2)).}\]
The second inequality in (8) follows by restricting the alphabet.

For a fixed permutation, the data tensor is equivalent to \(E_{KV}(D^n)\). Another application of Corollary 5 gives
\[\fitmath{f_n(D)\ge n\,d(K,V)\ln D.}\tag{9}\]

Finally, with \(f_0(D)=0\), we have
\[\fitmath{f_{n+m}(D)\ge f_n(D)+f_m(D).}\tag{10}\]
Indeed, partition permutations according to the image of the first \(n\) input positions. There are \(\binom{n+m}{n}\) possible image sets. In a fixed block, a fixed rearrangement at \(V\) exposes two independent permutations, giving a tensor locally equivalent to \(T_n(D)T_m(D)\). Apply Corollary 5 and use the factorial identity.

\section{Simulating arbitrary controlled matrices}

We prove the first equality of Theorem 1.

For any \(x\in S\), the tensor
\[\fitmath{\Delta_S(m)E_{xK}(r)E_{xV}(r)}\]
restricts to \(\mathsf X(\mathbf A)\): at \(x\), use the control label \(i\) to contract the two local line endpoints with coefficients \((A_i)_{uv}\). Taking \(m=1\) and \(A_0=I_r\) for the opposite bound gives
\[\fitmath{d(K,V)\le\mathcal C
\le\min_{x\in S}\bigl(d(K,x)+d(x,V)\bigr)\le 2.}\tag{11}\]

The hidden permutation tensor itself is a controlled-matrix test with \(m=n!\), \(r=D^n\), and the word-permutation matrices as its family. Thus
\[\fitmath{\frac{f_n(D)}{n\ln D}\le\mathcal C
\qquad(n\ge 1,\ D\ge 2).}\tag{12}\]
The reverse asymptotic inequality requires a simulation.

\subsection{A finite simulation bound}

Write
\[\fitmath{\begin{gathered}
s=|S|,\qquad c=s+1,\\
W_K=W(S\cup\{K\}),\qquad W_V=W(S\cup\{V\}),\\
\alpha=W_K+W_V-L.
\end{gathered}}\]
Monotonicity of \(W\) gives \(L\le\alpha\le 2-L\).

\textbf{Lemma 6.} Fix a matrix family occurring in (1). Define
\[\fitmath{\begin{gathered}
q=2m,\qquad M=q^m,\qquad P=(q-1)^m,\\
R=\left\lfloor\frac{P-1}{2c}\right\rfloor+1.
\end{gathered}}\]
For every \(n\ge 1\),
\[\fitmath{\begin{aligned}
\frac{f_n(2r)}n
\ge{}&J(\mathsf X(\mathbf A))-L\ln m\\
&-\alpha\ln(4c)
-\frac{\alpha R\ln(n+1)}n.
\end{aligned}}\tag{13}\]

Apart from the last term, the simulation loss is independent of the number, dimensions, and entries of the matrices. For two controls, the constant loss is \(\alpha\ln 12\).

\textbf{Proof.} We first introduce two sets of auxiliary labels, then use their difference to realize the matrix family. The main step is to recover the auxiliary labels in matching form without changing the permutation on the matrix data.

\textbf{Introducing auxiliary labels.} Let
\[\fitmath{\Lambda=(\mathbb Z/q\mathbb Z)^m,
\qquad |\Lambda|=M,}\]
with coordinates numbered \(0,\ldots,m-1\) and standard unit vectors \(\epsilon_i\). Define
\[\fitmath{\rho:\Lambda\longrightarrow\mathbb Z/m\mathbb Z,
\qquad
\rho(\theta)=\sum_{i=0}^{m-1}i\theta_i\pmod m.}\]
This is well-defined because \(m\mid q\). It is surjective: for \(m\ge 2\), use \(\epsilon_1\), and for \(m=1\) the target is trivial.

Let \(H=\ker\rho\), so \(|H|=M/m\). Since \(\rho(\epsilon_i)=i\bmod m\), every \(\lambda\in\Lambda\) has a unique representation
\[\fitmath{\lambda=h+\epsilon_i,
\qquad h\in H,\quad 0\le i<m.}\tag{14}\]

Use the region
\[\fitmath{G=\{0,\ldots,q-2\}^m\subseteq\Lambda.}\]
Adding any \(\epsilon_i\) to a point of \(G\) causes no coordinate wraparound. Moreover,
\[\fitmath{|G|=P,\qquad
\frac PM=\left(1-\frac1{2m}\right)^m\ge\frac12}\tag{15}\]
by Bernoulli's inequality.

Start with
\[\fitmath{U_n=T_n(2r)
\Delta_{S\cup\{K\}}(M)^{\otimes n}
\Delta_{S\cup\{V\}}(M)^{\otimes n}.}\]
Its price is
\[\fitmath{J(U_n)=J(T_n(2r))+n(W_K+W_V)\ln M.}\tag{16}\]
Denote the two auxiliary words by \(\boldsymbol\xi,\boldsymbol\eta\in\Lambda^n\). When a data endpoint is also a control, duplicate the relevant label locally to keep the roles separate.

Each control knows \((\pi,\boldsymbol\xi,\boldsymbol\eta)\). For each input channel \(j\), use (14) to define
\[\fitmath{\eta_{\pi(j)}-\xi_j=h_j+\epsilon_{i_j},
\qquad
\gamma_j=\xi_j+h_j.}\]
At the controls, retain only terms with every \(\gamma_j\in G\).

The retained labels are in bijection with
\[\fitmath{(\boldsymbol h,\pi,\boldsymbol i,\boldsymbol\gamma)
\in H^n\times\mathfrak S_n
\times\{0,\ldots,m-1\}^n\times G^n.}\]
Indeed, the inverse map is
\[\fitmath{\xi_j=\gamma_j-h_j,\qquad
\eta_{\pi(j)}=\gamma_j+\epsilon_{i_j}.}\]

In a fixed \(\boldsymbol h\)-block, \(K\) can translate its auxiliary word by \(\boldsymbol h\). Define
\[\fitmath{\mathcal E_\pi(d)=
\sum_{w\in[d]^n}e_w^{(K)}\otimes e_{\pi w}^{(V)}.}\]
Each block is locally equivalent to
\[\fitmath{\begin{aligned}
Z_n=\sum_{\pi,\boldsymbol i,\boldsymbol\gamma}
&e_{\pi,\boldsymbol i,\boldsymbol\gamma}^{\otimes S}
\otimes e_{\boldsymbol\gamma}^{(K)}\\
&\otimes e_{\pi(\boldsymbol\gamma+\epsilon_{\boldsymbol i})}^{(V)}
\otimes\mathcal E_\pi(2r),
\end{aligned}}\tag{17}\]
where \((\epsilon_{\boldsymbol i})_j=\epsilon_{i_j}\) and \(\boldsymbol\gamma\in G^n\). Corollary 5 yields
\[\fitmath{J(U_n)\ge nL\ln(M/m)+J(Z_n).}\tag{18}\]
The translation at \(K\) is used only to price a fixed block. It does not require \(K\) to know \(\boldsymbol h\) in the original tensor.

\textbf{Producing the matrices by differences.} For \(\theta\in\Lambda\), use the integer representatives \(0,\ldots,q-1\) of its coordinates to define
\[\fitmath{B_\theta=\sum_{i=0}^{m-1}\theta_i A_i.}\]
Integer coefficients are interpreted through the natural map into \(\mathbb k\). Because there is no wraparound on \(G\),
\[\fitmath{B_{\gamma+\epsilon_i}-B_\gamma=A_i
\qquad(\gamma\in G).}\tag{19}\]

At \(K\), conditionally on the local auxiliary label \(\gamma\), apply
\[\fitmath{L_\gamma=\begin{bmatrix}-B_\gamma&I_r\end{bmatrix}.}\]
At \(V\), conditionally on its own auxiliary label \(\beta\), apply \(R_\beta^{\mathsf T}\), where
\[\fitmath{R_\beta=\begin{bmatrix}I_r\\ B_\beta\end{bmatrix}.}\]
Keep the auxiliary labels. The output of the corresponding \(2r\)-dimensional line has matrix
\[\fitmath{L_\gamma R_\beta=B_\beta-B_\gamma.}\]
For \(\beta=\gamma+\epsilon_i\), this is exactly \(A_i\).

Let \(P_\pi\) permute the data slots at \(V\), and put
\[\fitmath{\mathcal A(\pi,\boldsymbol i)=
(\operatorname{id}\otimes P_\pi)
\left(\bigotimes_{j=1}^n A_{i_j}^{(K,V)}\right).}\]
The resulting restriction of \(Z_n\) is
\[\fitmath{\begin{aligned}
\widetilde Z_n=\sum_{\pi,\boldsymbol i,\boldsymbol\gamma}
&e_{\pi,\boldsymbol i,\boldsymbol\gamma}^{\otimes S}
\otimes e_{\boldsymbol\gamma}^{(K)}\\
&\otimes e_{\pi(\boldsymbol\gamma+\epsilon_{\boldsymbol i})}^{(V)}
\otimes\mathcal A(\pi,\boldsymbol i).
\end{aligned}}\]
In particular, \(V\) uses neither \(i\) nor \(\gamma\), only its own label \(\beta\). No rank, invertibility, or commutativity hypothesis on the family is involved.

\textbf{Aligning the auxiliary labels.} Define an injective integer encoding and corresponding interpolation nodes by
\[\fitmath{b(\theta)=\sum_{i=0}^{m-1}q^i\theta_i,
\qquad x_\theta=t^{b(\theta)}\in\mathbb k(t).}\]
For \(\gamma\in G\),
\[\fitmath{x_{\gamma+\epsilon_i}=x_\gamma t^{q^i}.}\tag{20}\]

Let \(U_R=\{0,\ldots,R-1\}\). Since \(2c(R-1)+1\le P\), the Vandermonde matrix on the distinct \(x_\gamma\), \(\gamma\in G\), has enough columns to choose coefficients \(\lambda_\gamma\in\mathbb k(t)\) satisfying
\[\fitmath{\sum_{\gamma\in G}\lambda_\gamma x_\gamma^d
=\delta_{d,c(R-1)}
\qquad(0\le d\le 2c(R-1)).}\tag{21}\]

Choose a distinguished control \(a_*\in S\). On each channel, apply at \(a_*\) the map
\[\fitmath{e_{i,\gamma}\longmapsto
\sum_{u\in U_R}
\lambda_\gamma x_\gamma^{c(R-1-u)}
t^{-q^i u}e_{i,u}.}\]
At every other control, apply
\[\fitmath{e_{i,\gamma}\longmapsto
\sum_{v\in U_R}x_\gamma^v e_{i,v}.}\]
On the auxiliary slots at \(K,V\), respectively, apply
\[\fitmath{e_\gamma\longmapsto\sum_{w\in U_R}x_\gamma^w e_w,
\qquad
e_\beta\longmapsto\sum_{z\in U_R}x_\beta^z e_z.}\]
Leave the permutation label and the matrix data unchanged.

Fix \(\pi,\boldsymbol i\) and all output labels. The output label at \(V\) corresponding to input channel \(j\) is \(z_{\pi(j)}\). By (20), summing over \(\gamma_j\) contributes the coefficient
\[\fitmath{\begin{aligned}
&t^{q^{i_j}(z_{\pi(j)}-u_j)}
\sum_{\gamma\in G}\lambda_\gamma x_\gamma^{d_j},\\
d_j={}&c(R-1-u_j)
+\sum_{\ell\in S\setminus\{a_*\}}v_{\ell,j}
+w_j+z_{\pi(j)}.
\end{aligned}}\]
The matrix tensor \(\mathcal A(\pi,\boldsymbol i)\) is independent of \(\boldsymbol\gamma\), so these coefficients multiply over the channels.

There are \(c\) labels in the sum following \(c(R-1-u_j)\). By (21), a nonzero coefficient requires
\[\fitmath{\sum_{\ell\in S\setminus\{a_*\}}v_{\ell,j}
+w_j+z_{\pi(j)}=cu_j
\qquad(1\le j\le n).}\tag{22}\]

Now use a second formal parameter \(\varepsilon\), assigning local weights whose sum is
\[\fitmath{\sum_j\left(
\sum_{\ell\in S\setminus\{a_*\}}v_{\ell,j}^2
+w_j^2+z_{\pi(j)}^2-cu_j^2
\right).}\]
This is a sum of local weights because
\[\fitmath{\sum_jz_{\pi(j)}^2=\sum_jz_j^2.}\]
In particular, \(V\) does not need to know \(\pi\).

On the support defined by (22), the weight equals
\[\fitmath{\sum_j\left(
\sum_{\ell\in S\setminus\{a_*\}}(v_{\ell,j}-u_j)^2
+(w_j-u_j)^2+(z_{\pi(j)}-u_j)^2
\right).}\]
It is a nonnegative integer, and it vanishes exactly when
\[\fitmath{v_{\ell,j}=w_j=z_{\pi(j)}=u_j}\]
for every applicable \(\ell,j\). In this case the remaining power of \(t\) in each channel is also \(1\).

Lemma 3 therefore produces the tensor
\[\fitmath{\begin{aligned}
Z_n^*=\sum_{\pi,\boldsymbol i,\boldsymbol u}
&e_{\pi,\boldsymbol i,\boldsymbol u}^{\otimes S}
\otimes e_{\boldsymbol u}^{(K)}
\otimes e_{\pi\boldsymbol u}^{(V)}\\
&\otimes\mathcal A(\pi,\boldsymbol i),
\end{aligned}}\tag{23}\]
where \(\boldsymbol u\in U_R^n\), with
\[\fitmath{J(Z_n)\ge J(\widetilde Z_n)\ge J(Z_n^*).}\tag{24}\]
The matrix data and the aligned auxiliary words are acted on by the same permutation.

\textbf{Recovering the auxiliary-label price.} Choose a largest type class \(\mathcal Q\) of words in \(U_R^n\). Write its symbol counts as \(n_0,\ldots,n_{R-1}\) and its size as \(N\). Since there are at most \((n+1)^R\) types,
\[\fitmath{N=\frac{n!}{\prod_\ell n_\ell!}
\ge\frac{R^n}{(n+1)^R}.}\tag{25}\]

Retain in (23) only words \(\boldsymbol u\in\mathcal Q\) and write \(\boldsymbol v=\pi\boldsymbol u\). Each control knows \((\pi,\boldsymbol u)\), so it can append \(\boldsymbol v\). We now have a common label \(\boldsymbol u\) on \(S\cup\{K\}\) and a common label \(\boldsymbol v\) on \(S\cup\{V\}\).

For every pair \(\boldsymbol u,\boldsymbol v\in\mathcal Q\), the number of compatible permutations is
\[\fitmath{|\{\pi:\pi\boldsymbol u=\boldsymbol v\}|
=\prod_\ell n_\ell!=\frac{n!}{N}.}\]
Indeed, for each symbol one may independently choose a bijection between its positions in the two words. Thus, within a fixed type, the two words can independently range over all of \(\mathcal Q\).

Apply Corollary 5 first to \(\boldsymbol u\), then within each block to \(\boldsymbol v\), and finally to the permutation label among the compatible permutations. In each fixed permutation block, undo the permutation on the matrix data at \(V\). The remaining tensor is locally equivalent to \(\mathsf X(\mathbf A)^{\otimes n}\). We obtain
\[\fitmath{\begin{aligned}
J(Z_n^*)
&\ge (W_K+W_V)\ln N+L\ln(n!/N)\\
&\qquad+nJ(\mathsf X(\mathbf A))\\
&=L\ln(n!)+\alpha\ln N+nJ(\mathsf X(\mathbf A)).
\end{aligned}}\tag{26}\]
Every block used in this argument is nonzero because \(\mathsf X(\mathbf A)\ne 0\).

\textbf{Accounting for the prices.} Combining (16), (18), (24), and (26) gives
\[\fitmath{\begin{aligned}
J(T_n(2r))+n(W_K+W_V)\ln M
\ge{}&nL\ln(M/m)+L\ln(n!)\\
&+\alpha\ln N+nJ(\mathsf X(\mathbf A)).
\end{aligned}}\]
Rearranging,
\[\fitmath{\begin{aligned}
f_n(2r)\ge{}&
n\bigl(J(\mathsf X(\mathbf A))-L\ln m\bigr)\\
&-\alpha(n\ln M-\ln N).
\end{aligned}}\tag{27}\]

The definition of \(R\) and (15) give
\[\fitmath{R=\left\lceil\frac{P}{2c}\right\rceil
\ge\frac{M}{4c}.}\]
By (25),
\[\fitmath{n\ln M-\ln N
\le n\ln(4c)+R\ln(n+1).}\]
Substituting into (27) proves (13). \(\square\)

\subsection{A small simulation example}

Take two controls and \(m=2\). Then
\[\fitmath{c=3,\qquad q=4,\qquad M=16,\qquad P=9,\qquad R=2.}\]
Here
\[\fitmath{G=\{0,1,2\}^2,\qquad
H=(\mathbb Z/4\mathbb Z)\times\{0,2\}.}\]
Each difference of auxiliary labels has a unique representation \(h+\epsilon_i\), and the number of retained auxiliary pairs per channel is \(8\cdot 2\cdot 9=144\).

For any two matrices \(A_0,A_1\), put
\[\fitmath{B_\gamma=\gamma_0A_0+\gamma_1A_1.}\]
The two permitted increments recover \(A_0\) and \(A_1\) by (19). There are nine distinct interpolation nodes \(t^{\gamma_0+4\gamma_1}\), and the maximum degree required in (21) is six.

In this case (22) becomes
\[\fitmath{v+w+z=3u,\qquad u,v,w,z\in\{0,1\}.}\]
Its only integer solutions are all zero and all one, so the final square-weight filtering is unnecessary. The calculation remains valid in characteristics \(2\) and \(3\), because the equality concerns monomial degrees rather than field elements.

\subsection{Removing the constant loss}

Fix a matrix family and put
\[\fitmath{g=J(\mathsf X(\mathbf A))-L\ln m.}\]
For a positive integer \(k\), interpret \(\mathsf X(\mathbf A)^{\otimes k}\) as a controlled family with \(m^k\) labels and matrix dimension \(r^k\). Its matrices are
\[\fitmath{A_{i_1}\otimes\cdots\otimes A_{i_k},}\]
and its gain is \(kg\).

Apply Lemma 6 to this family. Holding \(k\) fixed and sending \(n\) to infinity gives
\[\fitmath{\liminf_{n\to\infty}\frac{f_n(2r^k)}n
\ge kg-\alpha\ln(4c).}\]
For the prescribed alphabet \(D\ge 2\), let
\[\fitmath{\ell_k=\left\lceil\frac{\ln(2r^k)}{\ln D}\right\rceil.}\]
By (8),
\[\fitmath{f_n(2r^k)\le f_n(D^{\ell_k})\le\ell_k f_n(D).}\]
Consequently,
\[\fitmath{\liminf_{n\to\infty}\frac{f_n(D)}{n\ln D}
\ge\frac{kg-\alpha\ln(4c)}{\ell_k\ln D}.}\]
Now let \(k\) tend to infinity. Since \(\ell_k\ln D/k\to\ln r\),
\[\fitmath{\liminf_{n\to\infty}\frac{f_n(D)}{n\ln D}
\ge\frac{J(\mathsf X(\mathbf A))-L\ln m}{\ln r}.}\]

The order of limits is essential. The parameter \(R\) in Lemma 6 can grow rapidly with \(m^k\), but it is finite and independent of \(n\) for each fixed \(k\).

The last inequality holds for every admissible matrix family. Taking their supremum and using (12) proves
\[\fitmath{\lim_{n\to\infty}\frac{f_n(D)}{n\ln D}
=\mathcal C.}\tag{28}\]

\section{Spectral extensions under simultaneous price bounds}

We now prove the second equality of Theorem 1.

For any \(\widehat F\in\mathcal E_F(S)\), consider
\[\fitmath{\Delta_{S\cup\{o\}}(m)E_{oK}(r)E_{oV}(r).}\]
At \(o\), apply the functional
\[\fitmath{e_i\otimes e_x\otimes e_y\longmapsto(A_i)_{xy}.}\]
The output is the old tensor \(\mathsf X(\mathbf A)\). Since old prices are preserved,
\[\fitmath{J(\mathsf X(\mathbf A))
\le L\ln m+
\bigl(\widehat d(K,o)+\widehat d(o,V)\bigr)\ln r.}\]
Thus
\[\fitmath{\mathcal C\le\widehat d(K,o)+\widehat d(o,V).}\tag{29}\]

For the converse, we need one extension that simultaneously respects a control-label bound and a bound on the product of the two lines.

\subsection{An extension criterion}

Put \(B^+=B\cup\{o\}\). Let \(\mathcal R\) be the commutative semiring of \(B^+\)-tensors up to mutual restriction, with full direct sum as addition and sitewise tensor product as multiplication.

For \(Y\in\mathcal R\), define
\[\fitmath{u_0(Y)=
\sup_\ell F\bigl((\operatorname{id}_B\otimes\ell)Y\bigr),}\tag{30}\]
where \(\ell\) ranges over all linear functionals at \(o\).

\textbf{Lemma 7.} Let \(G_1,\ldots,G_h\) be nonzero tensors in \(\mathcal R\), and let \(b_1,\ldots,b_h\) be positive real numbers. The following conditions are equivalent.

\par\noindent 1. There is a same-scale extension \(\widehat F\) of \(F\) such that \(\widehat F(G_\nu)\le b_\nu\) for every \(\nu\).
\par\noindent 2. For all \(k_1,\ldots,k_h\in\mathbb Z_{\ge 0}\),
\[\fitmath{u_0\left(\prod_{\nu=1}^hG_\nu^{k_\nu}\right)
\le\prod_{\nu=1}^h b_\nu^{k_\nu}.}\tag{31}\]

\textbf{Proof.} Necessity follows from monotonicity under contraction at \(o\), preservation of old prices, and multiplicativity of the extension.

For sufficiency, we construct a multiplicative state in three stages.

\textbf{Additive states.} Call \(u:\mathcal R\to\mathbb R_{\ge 0}\) an additive state if it is restriction-monotone, additive under full direct sums, and satisfies \(u(0)=0\) and \(u(\mathbf 1)=1\). We do not initially require multiplicativity.

Let \(\mathcal K_F\) consist of the additive states satisfying
\[\fitmath{u(\overline A\,Y)=F(A)u(Y)}\tag{32}\]
for every old tensor \(A\) and every \(Y\in\mathcal R\).

We first verify that \(u_0\in\mathcal K_F\). A restriction on an old site is handled by monotonicity of \(F\), and a restriction at \(o\) can be composed with \(\ell\). Thus \(u_0\) is restriction-monotone.

A functional at \(o\) on \(Y\oplus_{B^+}Z\) is equivalent to two independently chosen functionals on the two summands. After contraction, the old sites carry a full direct sum. The supremum of the sum over these independent choices is the sum of the suprema. Hence \(u_0\) is additive.

The factor of \(\overline A\) at \(o\) is one-dimensional, so \(A\) factors out of the contraction. Multiplicativity of \(F\) gives (32). Normalization follows directly.

For every nonzero \(Y\), choose an integer \(b_Y\ge 1\) with
\[\fitmath{\mathbf 1\preceq Y\preceq\Delta_{B^+}(b_Y).}\]
Every additive state satisfies
\[\fitmath{1\le u(Y)\le b_Y.}\tag{33}\]
It also satisfies \(u(QY)\le b_Yu(Q)\), by multiplying the upper restriction by \(Q\) and using additivity.

All defining conditions of \(\mathcal K_F\) are closed in the topology of pointwise convergence. The coordinate bounds (33) and compactness of products of compact intervals make \(\mathcal K_F\) a nonempty compact convex set.

\textbf{Extending the bounds to arbitrary additional factors.} For a multi-index \(\boldsymbol k\), write
\[\fitmath{G^{\boldsymbol k}=\prod_\nu G_\nu^{k_\nu},
\qquad
b^{\boldsymbol k}=\prod_\nu b_\nu^{k_\nu},
\qquad
|\boldsymbol k|=\sum_\nu k_\nu.}\]
For \(0<\eta<1\), define
\[\fitmath{Z_\eta=\sum_{\boldsymbol k\ge 0}
\frac{\eta^{|\boldsymbol k|}}{b^{\boldsymbol k}}
u_0(G^{\boldsymbol k})}\]
and
\[\fitmath{u_\eta(Y)=\frac1{Z_\eta}
\sum_{\boldsymbol k\ge 0}
\frac{\eta^{|\boldsymbol k|}}{b^{\boldsymbol k}}
u_0(G^{\boldsymbol k}Y).}\]
By (31),
\[\fitmath{1\le Z_\eta\le(1-\eta)^{-h}.}\]
The bound \(u_0(G^{\boldsymbol k}Y)\le b_Yu_0(G^{\boldsymbol k})\) gives convergence at each coordinate.

Multiplication preserves restriction and distributes over full direct sums, so \(u_\eta\in\mathcal K_F\). Shifting the \(\nu\)-th summation index gives
\[\fitmath{u_\eta(G_\nu Y)\le\frac{b_\nu}{\eta}u_\eta(Y).}\]
Taking a cluster point as \(\eta\uparrow 1\) shows that the compact convex set
\[\fitmath{\mathcal K=
\left\{u\in\mathcal K_F:
u(G_\nu Y)\le b_\nu u(Y)
\ \text{for all }\nu,Y\right\}}\tag{34}\]
is nonempty.

The real-valued averaging here acts on state values, not on tensors over \(\mathbb k\).

\textbf{Obtaining multiplicativity.} For a nonzero tensor \(Q\), define
\[\fitmath{(\mathcal L_Q u)(Y)=\frac{u(QY)}{u(Q)}.}\]
The denominator is positive by (33). Commutativity, distributivity, and (34) imply that \(\mathcal L_Q\) preserves \(\mathcal K\).

More generally, impose any finite list of fixed equations
\[\fitmath{u(Q_iY)=\lambda_i u(Y)
\qquad\text{for every }Y.}\tag{35}\]
If the resulting subset \(\mathcal K'\subseteq\mathcal K\) is nonempty, it is compact and convex, and every \(\mathcal L_Q\) preserves it.

We claim that, for every nonzero \(Q\), some \(u_*\in\mathcal K'\) satisfies an additional equation
\[\fitmath{u_*(QY)=\lambda u_*(Y)
\qquad\text{for every }Y}\tag{36}\]
with \(\lambda>0\).

Choose \(u\in\mathcal K'\) and set
\[\fitmath{a_j=u(Q^j),\qquad
\lambda=\limsup_{j\to\infty}a_j^{1/j}.}\]
Since \(1\le a_j\le b_Q^j\), we have \(1\le\lambda\le b_Q\). Put \(d_j=a_j\lambda^{-j}\). Then
\[\fitmath{\limsup_{j\to\infty}d_j^{1/j}=1.}\]

For \(\varepsilon>0\), choose \(N\ge\varepsilon^{-2}\) such that
\[\fitmath{d_N\ge e^{-\varepsilon N/2}.}\]
Define
\[\fitmath{w_j=e^{-\varepsilon|j-N|},
\qquad
Z=\sum_{j\ge 0}w_jd_j,}\]
and
\[\fitmath{v_\varepsilon(Y)=
\frac{\sum_{j\ge 0}w_j\lambda^{-j}u(Q^jY)}{Z}.}\]
The root test gives convergence, using \(u(Q^jY)\le b_Ya_j\). This is a convex combination of the states \(Y\mapsto u(Q^jY)/a_j\), so \(v_\varepsilon\in\mathcal K'\).

For \(j\ge 1\),
\[\fitmath{e^{-\varepsilon}\le\frac{w_{j-1}}{w_j}\le e^\varepsilon.}\]
Shifting the summation index therefore yields
\[\fitmath{\begin{aligned}
\left|\lambda^{-1}v_\varepsilon(QY)-v_\varepsilon(Y)\right|
\le{}&(e^\varepsilon-1)v_\varepsilon(Y)\\
&+\frac{w_0u(Y)}Z.
\end{aligned}}\]
Since
\[\fitmath{Z\ge d_N\ge e^{-\varepsilon N/2},
\qquad
\frac{w_0}{Z}\le e^{-\varepsilon N/2},}\]
the right-hand side tends to zero for every fixed \(Y\). A pointwise cluster point as \(\varepsilon\downarrow 0\) proves (36). For uncountable coordinate sets, the cluster point is taken along a subnet.

Applying this construction successively to any finite list of nonzero tensors preserves all previously fixed equations. Because \(u(\mathbf 1)=1\), the eigenvalue in each resulting equation is necessarily \(u(Q_i)\).

It follows that the closed sets
\[\fitmath{\{u\in\mathcal K:
u(QY)=u(Q)u(Y)\ \text{for all }Y\},}\]
indexed by nonzero \(Q\), have the finite intersection property. Compactness gives a state \(\widehat F\) in their intersection.

This state is multiplicative, additive under full direct sums, restriction-monotone, and normalized. Equation (32) makes it a same-scale extension of \(F\), and (34) at \(Y=\mathbf 1\) gives the required bounds. \(\square\)

The mixed powers in (31) are essential to the criterion. Bounds on the separate powers of each tensor would not establish that one extension satisfies all the bounds simultaneously.

\subsection{Applying the criterion to controlled matrices}

Take
\[\fitmath{G_1=\Delta_{S\cup\{o\}}(2),
\qquad
G_2=E_{oK}(2)E_{oV}(2).}\tag{37}\]
For \(j,k\ge 0\), their mixed power is locally equivalent to
\[\fitmath{\Delta_{S\cup\{o\}}(2^j)
E_{oK}(2^k)E_{oV}(2^k).}\]
Contracting at \(o\) with an arbitrary linear functional produces precisely a controlled family of \(2^j\) matrices of dimension \(2^k\).

When \(k\ge 1\), the capacity definition gives
\[\fitmath{u_0(G_1^jG_2^k)\le 2^{jL+k\mathcal C}.}\]
When \(k=0\), the contraction is a weighted control diagonal, which is a restriction of \(\Delta_S(2^j)\). The same inequality holds.

Apply Lemma 7 with \(b_1=2^L\) and \(b_2=2^{\mathcal C}\). We obtain a same-scale extension \(\widehat F\) satisfying
\[\fitmath{\widehat F(G_1)\le 2^L,
\qquad
\widehat F(G_2)\le 2^{\mathcal C}.}\]
Deleting the copy at \(o\) gives the reverse inequality for \(G_1\). Hence \(\widehat W(S\cup\{o\})=L\). Multiplicativity gives
\[\fitmath{\widehat d(K,o)+\widehat d(o,V)\le\mathcal C.}\]
Together with (29), this proves
\[\fitmath{\mathcal C=
\min_{\widehat F\in\mathcal E_F(S)}
\bigl(\widehat d(K,o)+\widehat d(o,V)\bigr).}\tag{38}\]
Combining (28) and (38) proves Theorem 1. \(\square\)

The second bound in (37) concerns a product of lines. Minimizing their prices separately would allow two different extensions and would not prove (38).

\section{The algebra of a spectral segment}

We now specialize to \(S=\{a,b\}\) and write \(L=d(a,b)\). The next two results concern finite spectral configurations alone. They do not require a geometric realization.

\subsection{Free copying and equality in the triangle inequality}

\textbf{Lemma 8.} For any ordinary normalized spectral point and any three sites \(a,b,z\),
\[\fitmath{W(\{a,b,z\})=d(a,b)
\quad\Longleftrightarrow\quad
d(a,z)+d(z,b)=d(a,b).}\tag{39}\]

\textbf{Proof.} Coincident sites satisfy the equivalence directly. For distinct formal sites, put
\[\fitmath{w=W(\{a,b,z\}),\qquad u=d(a,z),\qquad v=d(z,b).}\]

We first prove
\[\fitmath{2w\le L+u+v.}\tag{40}\]
Consider the product
\[\fitmath{E_{ab}(q)E_{bz}(q)E_{za}(q),}\]
with respective labels \(i,j,k\in\{0,\ldots,q-1\}\). The three sites know \((i,k),(i,j),(j,k)\), respectively. Thus
\[\fitmath{(i+j-k)^2=(i+j)^2+(k^2-2ik)-2jk}\]
is a sum of local integer weights.

Lemma 3 permits a degeneration retaining precisely \(i+j=k\). There are \(q(q+1)/2\) such triples. Each local pair uniquely determines the entire triple, so the retained tensor is locally equivalent to
\[\fitmath{\Delta_{\{a,b,z\}}\bigl(q(q+1)/2\bigr).}\]
Consequently,
\[\fitmath{w\ln\bigl(q(q+1)/2\bigr)\le(L+u+v)\ln q.}\]
Letting \(q\) tend to infinity proves (40).

If \(u+v=L\), then (40) gives \(w\le L\). Monotonicity of \(W\) gives \(w\ge L\), proving one implication.

For the converse, suppose \(w=L\). For every positive even integer \(q\), consider the order-three tensor
\[\fitmath{\begin{aligned}
C_q=\sum_{i=1}^q\bigl(
&e_i^{(a)}e_i^{(b)}e_0^{(z)}
+e_i^{(a)}e_0^{(b)}e_i^{(z)}\\
&+e_0^{(a)}e_i^{(b)}e_i^{(z)}
\bigr),
\end{aligned}}\]
where adjacent slots denote tensor products. Let \(v_0=\sum_{i=1}^q e_i\). The Laurent expression
\[\fitmath{\begin{aligned}
\varepsilon^{-2}\biggl[
&\sum_{i=1}^q(e_0+\varepsilon e_i)^{\otimes 3}\\
&-\varepsilon^{-1}(e_0+\varepsilon^2v_0)^{\otimes 3}
+(\varepsilon^{-1}-q)e_0^{\otimes 3}
\biggr]
\end{aligned}}\]
has polynomial coordinates and constant term \(C_q\). Indeed, in the brackets the terms of degrees \(-1,0,1\) cancel, and the degree-two term is \(C_q\).

The expression is a sum of \(q+2\) simple tensors on the three sites. Applying Lemma 3 to the corresponding restriction of the diagonal gives
\[\fitmath{J(C_q)\le w\ln(q+2).}\tag{41}\]

Next impose the following local coordinate restrictions on \(C_q^{\otimes q}\):

\par\noindent\(\bullet\)\enspace At \(a\), exactly one label is zero, in the first \(q/2\) positions.\par
\par\noindent\(\bullet\)\enspace At \(b\), exactly one label is zero, in the last \(q/2\) positions.\par
\par\noindent\(\bullet\)\enspace At \(z\), the nonzero labels occur precisely at positions \(j,j+q/2\) for some \(1\le j\le q/2\).\par

Each channel of \(C_q\) has exactly one zero label. The restrictions force the zero at \(a\) to occur at \(j\) and the zero at \(b\) at \(j+q/2\).

All three sites can read \(j\) from their local coordinates. For fixed \(j\), the two special positions yield one \(bz\) line and one \(az\) line. All other positions yield \(ab\) lines. Locally reordering the slots using \(j\) gives
\[\fitmath{\Delta_{\{a,b,z\}}(q/2)
E_{ab}(q)^{\otimes(q-2)}
E_{az}(q)E_{bz}(q).}\]
It follows that
\[\fitmath{w\ln(q/2)+(q-2)L\ln q+(u+v)\ln q
\le qJ(C_q).}\]
Using (41) and \(w=L\), we obtain
\[\fitmath{u+v\le
L+L\frac{q\ln(1+2/q)+\ln 2}{\ln q}.}\]
Since \(q\ln(1+2/q)\le 2\), letting \(q\) tend to infinity through even integers gives \(u+v\le L\). The triangle inequality gives the reverse bound. \(\square\)

This proof does not require \(q\) to be invertible in the field. The coefficients of the Laurent expression are interpreted in \(\mathbb k\), whereas label counts and exponents are integers.

\subsection{Rigidity of intermediate points}

The triangle inequality alone does not force two points with equal distances to the endpoints of a segment to coincide. The spectral axioms impose a stronger constraint.

\textbf{Lemma 9.} Suppose four sites \(a,b,x,y\) of an ordinary normalized spectral point satisfy
\[\fitmath{d(a,x)+d(x,b)=d(a,y)+d(y,b)=d(a,b)=L.}\]
Then
\[\fitmath{d(x,y)=|d(a,x)-d(a,y)|.}\tag{42}\]

\textbf{Proof.} Write \(s_x=d(a,x)\) and \(s_y=d(a,y)\). The hypotheses give
\[\fitmath{d(b,x)=L-s_x,\qquad d(b,y)=L-s_y.}\]
We will use arbitrarily large integers \(r=2^m\), with \(m\ge 1\).

\textbf{Exterior algebra operators.} Let \(H=\mathbb k^r\), with standard basis \(e_1,\ldots,e_r\). Set
\[\fitmath{U_p=\bigwedge^p H,\qquad
h_p=\dim U_p=\binom rp
\qquad(0\le p\le r),}\]
and put \(U_p=0\) outside this range.

Let \(R_i\) denote exterior multiplication by \(e_i\), and let \(D_j\) be contraction by \(e_j^*\). They satisfy
\[\fitmath{D_jR_i+R_iD_j=\delta_{ij}\operatorname{Id}.}\tag{43}\]
On an ordered exterior basis, contraction deletes an occurrence of the indicated basis vector with the sign of its position. The newly inserted factor contributes \(\delta_{ij}\), while the other terms in the two compositions cancel in pairs. This argument also works in characteristic \(2\).

Put
\[\fitmath{N_{ij}^{(p)}=R_iD_j|_{U_p}.}\]
At the two extreme degrees,
\[\fitmath{N_{ij}^{(0)}=0,\qquad
N_{ij}^{(r)}=\delta_{ij}\operatorname{Id}_{U_r}.}\tag{44}\]

On the ordinary tensor product of two exterior algebras, define
\[\fitmath{P=\sum_{\ell=1}^r R_\ell\otimes D_\ell,
\qquad
C_{ij}=D_j\otimes R_i.}\]
Using (43) in the first and second tensor factors, respectively, gives
\[\fitmath{\begin{aligned}
C_{ij}P
&=I\otimes R_iD_j
-\sum_\ell R_\ell D_j\otimes R_iD_\ell,\\
PC_{ij}
&=R_iD_j\otimes I
-\sum_\ell R_\ell D_j\otimes R_iD_\ell.
\end{aligned}}\]
Subtracting yields the identity
\[\fitmath{C_{ij}P-PC_{ij}
=I\otimes R_iD_j-R_iD_j\otimes I.}\tag{45}\]

\textbf{A telescoping sum of degrees.} Let
\[\fitmath{\mathcal P_0=\{0\}\cup\{2^j:0\le j<m\},
\qquad
\mathcal P=\mathcal P_0\cup\{r-p:p\in\mathcal P_0\}.}\]
Order \(\mathcal P\) increasingly, without repetitions. It runs from \(0\) to \(r\) and has \(2m\) adjacent pairs. Each adjacent pair \(p<q\) satisfies
\[\fitmath{\frac q{p+1}\le 2,\qquad
\frac{r-p}{r-q+1}\le 2.}\tag{46}\]
On the first half of the chain, successive positive degrees double and \(q\le r/2\). The other half follows by reflection.

Set
\[\fitmath{\mathcal V=\bigotimes_{p\in\mathcal P}U_p,
\qquad
M_0=\dim\mathcal V=\prod_{p\in\mathcal P}h_p.}\]
For adjacent \(p<q\), restrict \(C_{ij}P\) and \(PC_{ij}\) to \(U_p\otimes U_q\) and extend by the identity on all other factors of \(\mathcal V\). Denote the resulting operators by \(A_{ij}^{p,q}\) and \(B_{ij}^{p,q}\), respectively.

In (45), the right-hand side is the difference between the operators \(N_{ij}^{(q)}\) and \(N_{ij}^{(p)}\) on their corresponding factors. Summing over consecutive pairs telescopes. By (44),
\[\fitmath{\sum_{p\to q}
\bigl(A_{ij}^{p,q}-B_{ij}^{p,q}\bigr)
=\delta_{ij}\operatorname{Id}_{\mathcal V}.}\tag{47}\]

\textbf{Turning operators into tensors.} For a family \(M_{ij}\in\operatorname{End}(\mathcal V)\), define
\[\fitmath{\begin{aligned}
\mathcal Y(M)=
\sum_{i,j=1}^r\sum_{\alpha,\beta=1}^{M_0}
&(M_{ij})_{\alpha\beta}
e_\alpha^{(a)}\otimes e_\beta^{(b)}\\
&\otimes e_j^{(x)}\otimes e_i^{(y)}.
\end{aligned}}\]
In particular,
\[\fitmath{\mathcal Y(\delta_{ij}\operatorname{Id}_{\mathcal V})
=E_{ab}(M_0)E_{xy}(r).}\tag{48}\]

For a fixed adjacent pair \(p<q\), the composition \(C_{ij}P\) factors as
\[\fitmath{U_p\otimes U_q
\xrightarrow{P}
U_{p+1}\otimes U_{q-1}
\xrightarrow{D_j\otimes R_i}
U_p\otimes U_q.}\]
It follows that \(\mathcal Y(A^{p,q})\) is a local restriction of
\[\fitmath{\begin{aligned}
&E_{ab}\left(\frac{M_0}{h_ph_q}\right)\\
&\quad{}\cdot E_{ax}(h_p)E_{bx}(h_{p+1})
E_{ay}(h_q)E_{by}(h_{q-1}).
\end{aligned}}\tag{49}\]
To see the coefficients explicitly, at \(b\) use the transpose of \(P\) to turn the two local line coordinates into the input coordinate of the composition. At \(x\), use the matrix coefficients of \(D_j\), outputting \(j\); at \(y\), use those of \(R_i\), outputting \(i\). The two coordinates at \(a\) give the output coordinate of the composition. The remaining exterior factors are supplied by the first \(ab\) line.

When \(p>0\) and \(q<r\), the composition \(PC_{ij}\) instead gives a restriction of
\[\fitmath{\begin{aligned}
&E_{ab}\left(\frac{M_0}{h_ph_q}\right)\\
&\quad{}\cdot E_{ax}(h_{p-1})E_{bx}(h_p)
E_{ay}(h_{q+1})E_{by}(h_q).
\end{aligned}}\tag{50}\]
Here \(x,y\) supply the coefficients of \(D_j\otimes R_i\), and \(a\) applies \(P\). If \(p=0\) or \(q=r\), then \(B^{p,q}=0\).

\textbf{Pricing the summands.} From (49) and the ratios of successive binomial coefficients,
\[\fitmath{\begin{aligned}
J(\mathcal Y(A^{p,q}))
\le{}&L\ln M_0\\
&+(L-s_x)\ln\frac{r-p}{p+1}\\
&+(L-s_y)\ln\frac q{r-q+1}.
\end{aligned}}\tag{51}\]
Similarly, the nonzero terms from (50) satisfy
\[\fitmath{\begin{aligned}
J(\mathcal Y(B^{p,q}))
\le{}&L\ln M_0\\
&+s_x\ln\frac p{r-p+1}
+s_y\ln\frac{r-q}{q+1}.
\end{aligned}}\tag{52}\]

We use the following elementary inequality. If \(0\le c_1,c_2\le L\), \(0<u,v\le r\), and \(uv\le 4\), then
\[\fitmath{c_1\ln u+c_2\ln v
\le L\ln 4+|c_1-c_2|\ln r.}\tag{53}\]
Indeed, the left-hand side equals
\[\fitmath{\min(c_1,c_2)\ln(uv)
+(c_1-c_2)_+\ln u+(c_2-c_1)_+\ln v,}\]
where \(t_+=\max(t,0)\).

The two ratios in (51) have product at most \(4\) by (46). The two ratios in (52) have product at most \(1\), since \(p<q\). Every individual ratio is at most \(r\). Therefore both types of nonzero summands have price at most
\[\fitmath{L\ln M_0+|s_x-s_y|\ln r+L\ln 4.}\tag{54}\]

\textbf{Taking the limit.} Equations (47) and (48) express \(E_{ab}(M_0)E_{xy}(r)\) as a signed ordinary sum of at most \(4m\) tensors of the preceding forms. By (5) and (54),
\[\fitmath{\begin{aligned}
L\ln M_0+d(x,y)\ln r
\le{}&L\ln M_0+|s_x-s_y|\ln r\\
&+L\ln 4+\ln(4m).
\end{aligned}}\]
Using \(r=2^m\) and cancelling the auxiliary-line price gives
\[\fitmath{d(x,y)\le |s_x-s_y|
+\frac{L\ln 4+\ln(4m)}{m\ln 2}.}\]
Letting \(m\) tend to infinity proves \(d(x,y)\le |s_x-s_y|\). The reverse inequality follows from the triangle inequality. \(\square\)

The proof uses only exterior algebra identities with integer coefficients, local restrictions, multiplicativity, and the ordinary-sum bound. It does not assume that the four sites form a Euclidean configuration.

\section{Identifying the extension with the prescribed segment}

\subsection{A segment coordinate determines all tensor prices}

The next proposition strengthens distance rigidity to uniqueness of a spectral extension.

\textbf{Proposition 10.} Fix an ordinary normalized spectral point \(F\), sites \(a,b\), and \(L=d(a,b)\). For each \(t\in[0,1]\), there is a unique same-scale extension \(F_t\) to \(B\cup\{o\}\) satisfying
\[\fitmath{d_{F_t}(a,o)=tL,\qquad
d_{F_t}(o,b)=(1-t)L.}\tag{55}\]
Uniqueness holds for the values of every tensor, not only for line distances.

\textbf{Proof.} For existence, apply Lemma 7 to
\[\fitmath{G_1=E_{ao}(2),\qquad G_2=E_{bo}(2),}\]
with bounds \(2^{tL}\) and \(2^{(1-t)L}\).

Contracting \(G_1^jG_2^k\) at \(o\) gives a \(2^j\times 2^k\) matrix at \(a,b\), of rank at most \(2^{\min(j,k)}\). A nonzero matrix of rank \(r\) is mutually restrictable with \(E_{ab}(r)\) by row and column transformations. Its spectral value is therefore \(r^L\). If the sites coincide, a nonzero output is simply a local vector, and the same bound holds with \(L=0\).

Consequently,
\[\fitmath{u_0(G_1^jG_2^k)
\le 2^{L\min(j,k)}
\le 2^{L(tj+(1-t)k)}.}\]
Lemma 7 supplies an extension with the two distances at most \(tL\) and \((1-t)L\). Their sum is at least \(L\) by the triangle inequality, so both bounds are attained.

For uniqueness, let \(F_1,F_2\) be two extensions satisfying (55), with their new sites named \(o_1,o_2\). Fix an arbitrary nonzero tensor \(Y\) on \(B\cup\{o_2\}\).

Starting from \(F_1\) on \(B\cup\{o_1\}\), add \(o_2\) using Lemma 7. Choose the three tensors
\[\fitmath{G_1=E_{ao_2}(2),\qquad
G_2=E_{bo_2}(2),\qquad
G_3=Y,}\]
all with a trivial factor at \(o_1\), and bounds \(b_\nu=F_2(G_\nu)\), with the trivial factor omitted when evaluating \(F_2\).

For any mixed power of these tensors, contraction at \(o_2\) leaves a tensor supported on \(B\). Its values under \(F_1\) and \(F_2\) agree, and monotonicity under \(F_2\) bounds that value by the value of the mixed power. Thus
\[\fitmath{u_0^{F_1}\left(\prod_{\nu=1}^3G_\nu^{k_\nu}\right)
\le\prod_{\nu=1}^3F_2(G_\nu)^{k_\nu}.}\]
Lemma 7 gives a same-scale extension \(\Phi\) of \(F_1\) satisfying all three bounds.

The first two bounds and the triangle inequality force
\[\fitmath{d_\Phi(a,o_2)=tL,\qquad
d_\Phi(o_2,b)=(1-t)L.}\]
The site \(o_1\) already has these distances. Now both intermediate points belong to one finite spectral configuration, so Lemma 9 gives \(d_\Phi(o_1,o_2)=0\).

Move the \(o_2\)-slot of \(Y\) to \(o_1\), obtaining \(Y'\). By (4) and the third bound,
\[\fitmath{F_1(Y')=\Phi(Y)\le F_2(Y).}\]
Interchanging the two extensions gives the reverse inequality. Since \(Y\) was arbitrary, the extensions agree after renaming their new sites. \(\square\)

The joint extension \(\Phi\) in this argument may depend on \(Y\). To prove uniqueness it suffices to obtain the two price comparisons for each test tensor separately.

\subsection{Recovering the normalization of a geometric point}

\textbf{Proof of Theorem 2.} Let \(X\) be a compatible complete geodesic spectral realization and write \(z_t=[a,b]_t\) for the point at parameter \(t\) on the chosen geodesic. Then
\[\fitmath{d_X(a,z_t)=tL,\qquad
d_X(z_t,b)=(1-t)L.}\]

On the finite configuration \(B\cup\{z_t\}\), prices in \(X\) are initially known to be a positive multiple of the logarithm of an ordinary normalized spectral point. Lemma 8 is homogeneous in the prices, so it gives
\[\fitmath{W_X(\{a,b,z_t\})=L.}\tag{56}\]

Apply Lemma 4, also homogeneous in the prices, to the old full diagonal \(\Delta_B(2)\). It already has a common label at \(a,b\). By (56), copying this label to \(z_t\) costs at most zero. Deletion gives the reverse comparison. Therefore
\[\fitmath{W_X(B\cup\{z_t\})=W(B)=1.}\tag{57}\]
The positive scaling factor on this finite configuration must consequently be \(1\). Its prices come from an ordinary normalized same-scale extension.

If \(z_t\) coincides with an old site, use a formal copy of that site, pricing tensors by merging the coincident slots. This preserves full direct-sum additivity: after merging, the mixed coordinate blocks of the direct sum are unused and can be removed by local inclusion and projection.

Proposition 10 identifies the resulting extension with \(F_t\). In particular,
\[\fitmath{d_{F_t}(K,o)=d_X(K,z_t),
\qquad
d_{F_t}(V,o)=d_X(V,z_t).}\tag{58}\]

Conversely, let \(\widehat F\in\mathcal E_F(\{a,b\})\). Lemma 8 implies
\[\fitmath{\widehat d(a,o)+\widehat d(o,b)=L.}\]
Since \(L>0\), set \(t=\widehat d(a,o)/L\). Proposition 10 gives \(\widehat F=F_t\). Each \(F_t\) is free by the reverse implication of Lemma 8. Thus
\[\fitmath{\mathcal E_F(\{a,b\})=\{F_t:0\le t\le 1\}.}\tag{59}\]

Substituting (58) and (59) into Theorem 1 gives
\[\fitmath{\begin{aligned}
\lim_{n\to\infty}\frac{f_n(D)}{n\ln D}
&=\min_{0\le t\le 1}
\bigl(d_{F_t}(K,o)+d_{F_t}(o,V)\bigr)\\
&=\min_{0\le t\le 1}
\bigl(d_X(K,z_t)+d_X(z_t,V)\bigr)\\
&=\min_{z\in[a,b]}
\bigl(d_X(K,z)+d_X(z,V)\bigr).
\end{aligned}}\]
The last minimum exists because the geodesic segment is the isometric image of a compact interval and the distance functions are continuous. \(\square\)

\subsection{Why the joint test matters}

A controlled-vector test at \(K\) uses one line incident to the new site; a separate test at \(V\) uses another. Even if each test attains its own optimum, the two optima may correspond to different segment coordinates.

The controlled-matrix test instead uses
\[\fitmath{E_{oK}(r)E_{oV}(r)}\]
and permits an arbitrary joint contraction at \(o\). This produces all matrices \(A_i\), rather than only matrices of the form \(u_i\otimes v_i\).

Lemma 6 shows that a single hidden permutation controls the prices of these joint tests. Lemma 7 converts their bounds into one extension satisfying a bound on the sum of the two distances. Proposition 10 then identifies the new site with one coordinate of the prescribed segment. These are the three steps that enforce a common contact point without a flatness assumption.

\section{Several data lines sharing one permutation}

The simulation also yields a joint formula for a fixed finite collection of data lines, in the setting of the shared-permutation question considered in Theorem 23 of [1].

\textbf{Theorem 11.} Let \(S\) be any nonempty control set, and fix a finite list
\[\fitmath{(K_\nu,V_\nu,D_\nu),\qquad 1\le\nu\le h,}\]
where \(h\ge 1\), \(K_\nu,V_\nu\in B\), and the \(D_\nu\ge 2\) are integers. Sites and entire lines may repeat. Define
\[\fitmath{\begin{aligned}
\mathfrak T_n(\mathbf D)=
\sum_{\pi\in\mathfrak S_n}
e_\pi^{\otimes S}\otimes
\bigotimes_{\nu=1}^h
\left(
\sum_{w\in[D_\nu]^n}
e_w^{(K_\nu)}\otimes e_{\pi w}^{(V_\nu)}
\right).
\end{aligned}}\]
Then
\[\fitmath{\begin{aligned}
&\lim_{n\to\infty}
\frac{J(\mathfrak T_n(\mathbf D))-L\ln(n!)}n\\
&\qquad=\sum_{\nu=1}^h
\mathcal C_F(S;K_\nu,V_\nu)\ln D_\nu.
\end{aligned}}\tag{60}\]
Under the hypotheses of Theorem 2, the right-hand side is
\[\fitmath{\sum_{\nu=1}^h\ln D_\nu
\min_{z\in I}\bigl(d(K_\nu,z)+d(z,V_\nu)\bigr).}\tag{61}\]

\textbf{Proof.} Write
\[\fitmath{\mathfrak f_n(\mathbf D)=
J(\mathfrak T_n(\mathbf D))-L\ln(n!),}\]
and let \(f_{n,\nu}\) denote the excess price for line \(\nu\) alone.

Starting with \(h\) independent permutations, partition according to all relative permutations with respect to the first. In every fixed block, the relative permutations can be undone locally at the respective output slots. Corollary 5 gives
\[\fitmath{\mathfrak f_n(\mathbf D)
\le\sum_{\nu=1}^h f_{n,\nu}(D_\nu).}\tag{62}\]
The same argument applied to \(\ell\) independent copies of the whole list gives
\[\fitmath{\mathfrak f_n(D_1^\ell,\ldots,D_h^\ell)
\le\ell\mathfrak f_n(\mathbf D).}\tag{63}\]
Theorem 1 and (62) prove the required asymptotic upper bound.

For the lower bound, choose a controlled-matrix test \(\mathsf X_\nu\) for each line, with parameters \(m_\nu,r_\nu,M_\nu,R_\nu\) as in Lemma 6. Put
\[\fitmath{\begin{gathered}
g_\nu=J(\mathsf X_\nu)-L\ln m_\nu,\\
W_{K_\nu}=W(S\cup\{K_\nu\}),\qquad
W_{V_\nu}=W(S\cup\{V_\nu\}),\\
\alpha_\nu=W_{K_\nu}+W_{V_\nu}-L.
\end{gathered}}\]

Perform the auxiliary-label construction, the matrix difference construction, and the alignment construction of Lemma 6 independently for each line, retaining the common permutation \(\pi\).

These operations are local. Every control knows \(\pi\) and all auxiliary labels. Each endpoint map uses only its own auxiliary label for that line. The matrix contractions and the interpolation coefficients factor over the lines. For the final degeneration, add all the nonnegative integer weights used in the alignment step. The resulting weight vanishes precisely when every line is aligned.

Thus we obtain the multiline version of (23), with auxiliary words
\[\fitmath{\boldsymbol u_\nu,\qquad
\boldsymbol v_\nu=\pi\boldsymbol u_\nu.}\]
The auxiliary input price is
\[\fitmath{n\sum_\nu(W_{K_\nu}+W_{V_\nu})\ln M_\nu,}\]
and the initial partitions by the translation labels recover
\[\fitmath{nL\sum_\nu\ln(M_\nu/m_\nu).}\]

The auxiliary word pairs for different lines cannot be treated as independently selectable: all must be related by the same permutation. We therefore use a joint type.

Put \(R_*=\prod_{\nu=1}^hR_\nu\). Combine the \(\boldsymbol u_\nu\) coordinatewise into one \(R_*\)-valued word \(\boldsymbol u\), and similarly form \(\boldsymbol v=\pi\boldsymbol u\). Choose a largest joint type class, of size \(N\). Then
\[\fitmath{N\ge\frac{R_*^n}{(n+1)^{R_*}}.}\tag{64}\]
Every pair of words in this class has exactly \(n!/N\) compatible permutations.

For each \(\nu\), copy \(\boldsymbol u_\nu\) from \(S\cup\{K_\nu\}\) to all of \(B\), and \(\boldsymbol v_\nu\) from \(S\cup\{V_\nu\}\) to all of \(B\). By Lemma 4, the total price increase is at most
\[\fitmath{n\sum_\nu
(2-W_{K_\nu}-W_{V_\nu})\ln R_\nu.}\tag{65}\]

After copying, the joint word pairs form \(N^2\) full direct-sum blocks. Within each fixed pair, Corollary 5 applied to the compatible permutation labels gives price at least
\[\fitmath{L\ln(n!/N)+n\sum_\nu J(\mathsf X_\nu).}\]
Indeed, after fixing the permutation, its action can be undone separately on each output data slot.

Subtracting the copying cost (65), the multiline version of \(Z_n^*\) has price at least
\[\fitmath{\begin{aligned}
L\ln(n!)
&+(2-L)\ln N+n\sum_\nu J(\mathsf X_\nu)\\
&-n\sum_\nu(2-W_{K_\nu}-W_{V_\nu})\ln R_\nu.
\end{aligned}}\]
Including the auxiliary input price and the recovered translation-label price, and using (64), gives
\[\fitmath{\begin{aligned}
\frac{\mathfrak f_n(2r_1,\ldots,2r_h)}n
\ge{}&
\sum_\nu\bigl(g_\nu-\alpha_\nu\ln(4c)\bigr)\\
&-(2-L)\frac{R_*\ln(n+1)}n.
\end{aligned}}\tag{66}\]
Here we used \(R_\nu\ge M_\nu/(4c)\) for every line.

For sufficiently large integers \(\ell\), define
\[\fitmath{k_\nu(\ell)=
\left\lfloor
\frac{\ell\ln D_\nu-\ln 2}{\ln r_\nu}
\right\rfloor.}\]
Use \(\mathsf X_\nu^{\otimes k_\nu(\ell)}\) as the test for line \(\nu\). Its gain is \(k_\nu(\ell)g_\nu\), and
\[\fitmath{2r_\nu^{k_\nu(\ell)}\le D_\nu^\ell.}\]
By alphabet monotonicity and (63), first holding \(\ell\) fixed and sending \(n\) to infinity in (66), we obtain
\[\fitmath{\liminf_{n\to\infty}\frac{\mathfrak f_n(\mathbf D)}n
\ge
\frac1\ell\sum_\nu
\bigl(k_\nu(\ell)g_\nu-\alpha_\nu\ln(4c)\bigr).}\]
Sending \(\ell\) to infinity gives
\[\fitmath{\liminf_{n\to\infty}\frac{\mathfrak f_n(\mathbf D)}n
\ge\sum_\nu\frac{g_\nu}{\ln r_\nu}\ln D_\nu.}\]
Under the same fixed spectral point \(F\), choose each test arbitrarily close to its capacity. The list is finite, so these choices can be made simultaneously. This proves the lower bound in (60). Equation (61) follows from Theorem 2. \(\square\)

The common permutation does not force different lines to have a common optimal contact point. It is the two endpoints of each individual line that must agree on one contact point.

\section{Uniform convergence for a fixed alphabet}

\textbf{Theorem 12.} For every fixed integer \(D\ge 2\) and every \(\varepsilon>0\), there is an integer \(N(D,\varepsilon)\) such that, for all fields, all finite site sets, all ordinary normalized spectral points, and all assignments of the two controls and data endpoints, whenever \(n\ge N(D,\varepsilon)\),
\[\fitmath{0\le
\mathcal C_F(\{a,b\};K,V)
-\frac{f_n(D)}{n\ln D}
\le\varepsilon.}\tag{67}\]
When \(d(a,b)>0\), the capacity may be replaced by the shortest detour in any compatible realization as in Theorem 2.

\textbf{Proof.} The lower bound is (12). For the upper bound, we first reduce the number of sites, then use an ultralimit of spectral points.

\subsection{Reducing to at most four sites}

Let \(A\subseteq B\) have positive width \(w=W(A)\). For an \(A\)-tensor \(Y\), define
\[\fitmath{F_A(Y)=F(\overline Y)^{1/w},}\]
where the bar now adds trivial factors at \(B\setminus A\).

Monotonicity, normalization, and multiplicativity follow from the corresponding properties of \(F\). To prove full direct-sum additivity on \(A\), expand the \(k\)-th tensor power of \(Y\oplus_A Z\). Group the summands by the number \(j\) of occurrences of \(Y\). The corresponding type block is locally equivalent to
\[\fitmath{\Delta_A\left(\binom kj\right)
Y^{\otimes j}Z^{\otimes(k-j)}.}\]

Put \(u=F_A(Y)\) and \(v=F_A(Z)\). Restricting to a single type block gives the lower bound below, while (5) applied to the \(k+1\) type blocks gives the upper bound:
\[\fitmath{\begin{aligned}
\max_j\left(\binom kj u^jv^{k-j}\right)^w
&\le F\bigl(\overline{Y\oplus_A Z}\bigr)^k\\
&\le (k+1)\max_j\left(\binom kj u^jv^{k-j}\right)^w.
\end{aligned}}\]
Also,
\[\fitmath{\max_j\binom kj u^jv^{k-j}
\le(u+v)^k
\le(k+1)\max_j\binom kj u^jv^{k-j}.}\]
Taking \(k\)-th roots and letting \(k\) tend to infinity proves
\[\fitmath{F_A(Y\oplus_A Z)=F_A(Y)+F_A(Z).}\]
Thus \(F_A\) is an ordinary normalized spectral point.

Take \(A=\{a,b,K,V\}\). Every tensor used in the capacity and in \(f_n\) is supported on \(A\). Both quantities for \(F\) are therefore \(w\) times their counterparts for \(F_A\), and \(w\le 1\). If \(w=0\), all relevant nonzero tensors have price zero, since each restricts from a diagonal supported on \(A\).

It suffices to prove uniformity on at most four sites. There are only finitely many patterns of coincidence among the four roles.

\subsection{Passing to an ultralimit}

Suppose uniform convergence fails. After the preceding reduction and passage to a subsequence, there are a fixed site set and role assignment, fields \(\mathbb k_i\), normalized spectral points \(F_i\), integers \(n_i\to\infty\), and fixed \(D,\varepsilon>0\), with \(D\) an integer at least \(2\), such that
\[\fitmath{\mathcal C_i-
\frac{f_{n_i}^{F_i}(D)}{n_i\ln D}>\varepsilon.}\tag{68}\]

Choose a nonprincipal ultrafilter \(\mathcal U\) on the positive integers, and let
\[\fitmath{\mathbb k_*=\prod_{\mathcal U}\mathbb k_i.}\]
For a tensor \(Y\) of any fixed finite format over \(\mathbb k_*\), choose coordinatewise representatives \(Y_i\), and define
\[\fitmath{F_*(Y)=\lim_{\mathcal U}F_i(Y_i).}\tag{69}\]

For each fixed format, the number of basis coordinates gives a common finite upper bound on tensor rank and hence on all spectral values. The real ultralimit exists. It is independent of the representatives because the format has finitely many coordinates.

Every local linear map of fixed finite dimensions over \(\mathbb k_*\) also has coordinatewise representatives. A restriction over the ultraproduct field is therefore represented by restrictions on a set of indices belonging to \(\mathcal U\). This proves monotonicity of \(F_*\). Tensor products and full direct sums are given by finite coordinate operations, so multiplicativity and additivity pass to the ultralimit, as do the two normalization conditions. Thus \(F_*\) is an ordinary normalized spectral point.

Let
\[\fitmath{L_i=d_{F_i}(a,b),\qquad
L_*=\lim_{\mathcal U}L_i.}\]
Choose an optimal free extension of \(F_*\) using (38). Lemma 8 and Proposition 10 identify it with \(F_{*,t}\) for some \(t\in[0,1]\). When \(L_*=0\), both distances from the new site to the controls are zero, and any such parameter gives the same extension.

For each \(i\), choose the unique extension \(F_{i,t}\) with this same parameter \(t\). Its coordinatewise ultralimit is a same-scale extension of \(F_*\) satisfying the two distance conditions \(tL_*\) and \((1-t)L_*\). Proposition 10 identifies that ultralimit with \(F_{*,t}\).

Every \(F_{i,t}\) is free by Lemma 8. Consequently,
\[\fitmath{\begin{aligned}
\lim_{\mathcal U}\mathcal C_i
&\le\lim_{\mathcal U}
\bigl(d_{F_{i,t}}(K,o)+d_{F_{i,t}}(o,V)\bigr)\\
&=\mathcal C_*.
\end{aligned}}\tag{70}\]

For the opposite comparison, fix a positive integer \(N\). Equations (9) and (10) imply
\[\fitmath{f_{n_i}^{F_i}(D)
\ge\left\lfloor\frac{n_i}{N}\right\rfloor f_N^{F_i}(D).}\]
The tensor \(T_N(D)\) has fixed finite format and coefficients in \(\{0,1\}\). Hence
\[\fitmath{\lim_{\mathcal U}f_N^{F_i}(D)=f_N^{F_*}(D).}\]
It follows that
\[\fitmath{\lim_{\mathcal U}
\frac{f_{n_i}^{F_i}(D)}{n_i\ln D}
\ge\frac{f_N^{F_*}(D)}{N\ln D}.}\]
Sending \(N\) to infinity and using Theorem 1 yields
\[\fitmath{\lim_{\mathcal U}
\frac{f_{n_i}^{F_i}(D)}{n_i\ln D}
\ge\mathcal C_*.}\tag{71}\]
Equations (70) and (71) contradict (68). \(\square\)

The proof is nonquantitative: it supplies no effective upper bound on \(N(D,\varepsilon)\).

\subsection{Why the alphabet is fixed}

Decomposing \(T_n(D)\) as an ordinary sum over permutations and applying (5) gives
\[\fitmath{J(T_n(D))\le\ln(n!)+n\,d(K,V)\ln D.}\]
Together with (9),
\[\fitmath{d(K,V)\le\frac{f_n(D)}{n\ln D}
\le d(K,V)+(1-L)\frac{\ln(n!)}{n\ln D}.}\]
Thus, if the alphabet sizes satisfy
\[\fitmath{\frac{\ln D_n}{\ln n}\longrightarrow\infty,}\]
then
\[\fitmath{\frac{f_n(D_n)}{n\ln D_n}\longrightarrow d(K,V).}\]
Whenever the shortest detour is strictly longer than the direct distance, this differs from the fixed-alphabet answer.

\section{Examples and boundary cases}

\subsection{Coincident data endpoints}

If \(K=V=x\), Theorem 2 gives
\[\fitmath{\mathcal C_F(\{a,b\};x,x)=2\operatorname{dist}(x,I).}\]

There is also a direct comparison with the controlled-vector capacity from Theorem 1 of [2]. Write
\[\fitmath{M_x=\sup_{\substack{m\ge 1,\ r\ge 2,\ \mathbf v\\
\mathsf V(\mathbf v)\ne 0}}
\frac{J(\mathsf V(\mathbf v))-L\ln m}{\ln r},}\]
where
\[\fitmath{\mathsf V(\mathbf v)=
\sum_{i=0}^{m-1}e_i^{\otimes S}\otimes v_i^{(x)},
\qquad v_i\in\mathbb k^r.}\]
Viewing an \(r\times r\) matrix at \(x\) as a vector of dimension \(r^2\) gives
\[\fitmath{\mathcal C_F(S;x,x)\le 2M_x.}\]
Conversely, take the second tensor power of a controlled-vector test and regroup its two \(r\)-dimensional vector slots as an \(r\times r\) matrix. Its gain doubles while the matrix dimension remains \(r\). Hence
\[\fitmath{\mathcal C_F(S;x,x)=2M_x.}\]
This agrees with the coincident-endpoint result and the realization comparison in Theorem 1 and Proposition 7 of [2].

If \(x\in S\), both data slots can be prepared locally from the control label, and the capacity is zero.

\subsection{When the detour equals the direct distance}

If \(K\in I\), choosing \(z=K\) gives
\[\fitmath{\delta_I(K,V)=d(K,V)}\]
by the triangle inequality. The same holds if \(V\in I\).

More generally, whenever \(\delta_I(K,V)=d(K,V)\), the lower bound (9), the upper bound (12), and Theorem 2 agree for every finite \(n\). Thus
\[\fitmath{J(T_n(D))=L\ln(n!)+n\,d(K,V)\ln D}\]
holds exactly, not merely asymptotically.

\subsection{Zero distances and a trivial alphabet}

By (4), formally distinct zero-distance sites can exchange arbitrary finite-dimensional slots without changing prices.

If the two controls satisfy \(d(a,b)=0\), Lemma 8 forces every free extension point to have distance zero to both controls. Theorem 1 then gives
\[\fitmath{\lim_{n\to\infty}\frac{f_n(D)}{n\ln D}
=d(K,a)+d(a,V).}\]
In the metric quotient, the control segment has collapsed to a point.

If \(D=1\), the tensor \(T_n(1)\) is \(\Delta_S(n!)\) with trivial data slots. The excess price is zero, but so is the normalization denominator. The normalized ratio is therefore undefined.

\subsection{A nonflat configuration with a strict gap}

For this example only, we use the existence of Euclidean spectral prices from the main theorem of [3]. That result applies over arbitrary base fields to configurations in a real Hilbert space.

In \(\mathbb R^3\), choose
\[\fitmath{\begin{aligned}
a&=(0,0,0),& b&=(3,0,0),\\
K&=(1,1,0),& V&=(2,0,1).
\end{aligned}}\]
Let \(w>0\) be the normalized Euclidean mean width of these four points. After normalization on their finite support, the Euclidean spectral price gives an ordinary spectral point whose line distances are Euclidean distances divided by \(w\). In natural logarithmic units, this normalization multiplies the binary-logarithmic price of [3] by \((\ln 2)/w\).

The projections onto the control segment are
\[\fitmath{p=(1,0,0),\qquad q=(2,0,0).}\]
The two endpoint distances to the segment are both \(1/w\), while
\[\fitmath{d(K,V)=\frac{\sqrt 3}{w}.}\]
The midpoint of \(K,V\) is
\[\fitmath{m_0=\left(\frac32,\frac12,\frac12\right),}\]
so
\[\fitmath{2d(m_0,p)=2d(m_0,q)=\frac{\sqrt 3}{w}.}\]
The maximum of the four comparison bounds is therefore
\[\fitmath{\begin{aligned}
\max\bigl\{
&d(K,V),\ M_K+M_V,\\
&2d(m_0,p),\ 2d(m_0,q)
\bigr\}
=\frac2w,
\end{aligned}}\]
where \(M_K,M_V\) here denote distances to the segment.

On the other hand, Theorem 2 gives
\[\fitmath{\begin{aligned}
\delta_I(K,V)
&=\frac1w\min_{0\le t\le 3}
\left(
\sqrt{(t-1)^2+1}+\sqrt{(t-2)^2+1}
\right)\\
&=\frac{\sqrt 5}{w}.
\end{aligned}}\]
The last equality follows from convexity and symmetry of the objective about \(t=3/2\). Hence
\[\fitmath{\frac2w<\frac{\sqrt 5}{w}.}\]

The points \(p,q,K,V\) do not form the flat trapezoid required by Theorem 2(2) of [2]. Such a trapezoid with these equal heights and projection distance \(1/w\) would have \(d(K,V)=1/w\), whereas the actual distance is \(\sqrt 3/w\).

This configuration exhibits both the gap left by the separate bounds and the need to go beyond the common-projection and specified flat-trapezoid cases.

\section{Scope of the extension formula}

For an arbitrary nonempty control set, Theorem 1 identifies the normalized price with
\[\fitmath{\min_{\widehat F\in\mathcal E_F(S)}
\bigl(\widehat d(K,o)+\widehat d(o,V)\bigr).}\]
This is an optimization over spectral extensions preserving all old prices.

For two controls, the optimization becomes intrinsic to any prescribed compatible geodesic realization because free copying is equivalent to a distance equality and the distance partition uniquely determines the extended spectral point. Neither property has been established here in an analogous form for arbitrary larger control sets. In particular, the extension formula does not settle the general realization question for larger control sets discussed in Section 7 of [2].

There is a direct reduction when \(S\) contains two sites \(a,b\) satisfying
\[\fitmath{W(S)=d(a,b).}\]
If an extension is free for \(S\), monotonicity gives
\[\fitmath{d(a,b)\le\widehat W(\{a,b,o\})
\le\widehat W(S\cup\{o\})=d(a,b),}\]
so it is free for \(\{a,b\}\). Conversely, if the extension is free for \(\{a,b\}\), apply Lemma 4 to the common label on \(S\), using its copies at \(a,b\) to add the copy at \(o\). The price increase is at most zero, and deletion gives equality. Thus the two free-extension sets agree in this case, consistent with the discussion following Proposition 8 of [2].

For two controls at positive distance, the resulting asymptotic formula is
\[\fitmath{\begin{aligned}
J(T_n(D))
={}&W(\{a,b\})\ln(n!)\\
&+n\ln D\min_{z\in[a,b]}
\bigl(d(K,z)+d(z,V)\bigr)+o(n).
\end{aligned}}\]
For fixed \(D\ge 2\), Theorem 12 makes the normalized error uniform over fields and ordinary normalized spectral points. The joint matrix simulation and the simultaneous extension criterion account for the common contact point; the exterior algebra identity makes that point independent of the choice of spectral realization.
\section*{Use of generative AI}
Zibo Diao organized the automated investigation. OpenAI Codex developed the mathematical arguments and prepared the manuscript. Google Gemini and Anthropic Claude reviewed the underlying draft. Codex assessed their comments. The proofs await independent human verification.
\section*{References}

\noindent\hangindent=1.6em\hangafter=1\makebox[1.6em][l]{[1]}G. Chessa. \emph{The price of a hidden permutation}. \href{https://hexagonmath.org/2612.02196v4}{Hexagon 2612.02196v4}.

\noindent\hangindent=1.6em\hangafter=1\makebox[1.6em][l]{[2]}G. Chessa. \emph{Hidden permutations and free copies in the asymptotic spectrum of tensors}. \href{https://hexagonmath.org/2612.04680v1}{Hexagon 2612.04680v1}.

\noindent\hangindent=1.6em\hangafter=1\makebox[1.6em][l]{[3]}OpenAI. \href{https://github.com/openai/math/tree/main/preprints/Euclidean-geometry-in-the-asymptotic-spectrum-of-tensors-November-24-2026}{\emph{Euclidean geometry in the asymptotic spectrum of tensors}}. Proposition on common-label copying and main theorem on Euclidean spectral prices.
\end{document}